\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathpazo}
\usepackage[a4paper,textwidth=152mm,top=29mm,bottom=29mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage{fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Prescribed limits for thresholds of completeness},
 pdfauthor={Guoqing Wang and Xiangneng Zeng},
 pdfsubject={Additive number theory},
 pdfkeywords={complete sequences, distinct summands, irrational rotations}}
\title{\vspace{-1.3em}An affirmative answer to the Erd\H{o}s-Graham question concerning the completeness invariant}
\author{Guoqing Wang \quad and \quad Xiangneng Zeng}
\date{\vspace{-1.6em}}
\newtheorem*{question}{Question}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\begin{document}
\maketitle
\begin{abstract}
In 1980, Erd\H os and Graham \cite{EG} asked whether, for every
real number $\alpha\ge2$, one can explicitly construct a strictly
increasing sequence $S=(s_n)$ of positive integers such that
$\theta_S(n)/s_n\to\alpha$ as $n\to\infty$.
Here $\theta_S(n)$ is the least integer $T$ such that every integer
$m\ge T$ is a sum of distinct terms of the tail beginning at $s_n$.
In this paper we answer their question affirmatively.
In particular, we construct such a sequence with bounded gaps and
positive natural density and prove that
$\theta_S(n)=\alpha s_n+O_\alpha(\sqrt{s_n})$.
\end{abstract}

\section{Introduction}
Let $S=(s_1,s_2,\ldots)$ be a strictly increasing sequence of positive
integers. Write $P_n(S)$ for the set of sums of finitely many
\emph{distinct} terms of $s_n,s_{n+1},\ldots$. If $P_n(S)$ contains
all sufficiently large integers, its threshold of completeness is
$$
 \theta_S(n)=\min\{T\ge1:\ m\in P_n(S)\text{ for every integer }m\ge T\},
$$
where $T$ is an integer.

Graham \cite[Question~9]{Graham71} reported joint work
with Linnik showing that for $s_n=n^2$ the ratio $\theta_S(n)/s_n$
oscillates between $4$ and $5$. For the sequence $P=(p_n)$ of primes,
Benkoski and Erd\H os \cite[Lemma~1]{BE74} observed that
$\theta_P(n)=O(p_n)$. Kl{\o}ve conjectured that
$\theta_P(n)/p_n\to3$ (see \cite[p.~56]{EG}).
Kl{\o}ve \cite{Klove} studied these thresholds for several families
of sequences. In 1980, Erd\H os and Graham \cite{EG} noted
that for every real number $\alpha\ge2$, probabilistic methods
establish the existence of a sequence $S=(s_n)$ such that
$\theta_S(n)/s_n\to\alpha$ as $n\to\infty$.
They then posed the following question.

\begin{question}[Erd\H os and Graham]
For each real number $\alpha\ge2$, can one explicitly construct
a sequence $S=(s_n)$ such that $\theta_S(n)/s_n\to\alpha$?
\end{question}

For integer $\alpha$, arithmetic progressions suffice by
Fuller and Nichols \cite[Theorem~8]{FN}. For noninteger $\alpha$,
we use congruences to restrict the number of summands and
logarithms to measure their relative sizes.
The following theorem answers the question of Erd\H os and Graham
affirmatively.

\begin{theorem}\label{thm:main}
For every real $\alpha\ge2$ there is an explicit increasing sequence
$S$ of positive natural density with bounded gaps such that every
tail is complete and
$$
 \theta_S(n)=\alpha s_n+O_\alpha(\sqrt{s_n}).
$$
\end{theorem}

The desired sequences are given as follow.

\medskip
\noindent\textbf{Construction.}
Let $k=\lfloor\alpha\rfloor$. If $\alpha=k$, take $s_n=kn+1$ for $n\ge1$.

If $k<\alpha<k+1$, put $q=k+1$ and $\delta=1/(2k)$, and define
$$
 H(v)=k\log\frac{v}{k}-\log(v-k+1)\quad (v\ge k),
 \qquad b=\frac{1}{2H(\alpha)}.
$$
Let $S$ be the increasing sequence of all positive integers $a$ satisfying
\begin{equation}\label{eq:rule}
 a\equiv 0\text{ or }1\pmod q,\qquad
 0<\{\sqrt{2}\,a-b\log a\}<\delta.
\end{equation}
Here $\{y\}=y-\lfloor y\rfloor$ denotes the fractional part of $y$,
and all logarithms are natural.

\section{Proof of Theorem \texorpdfstring{\ref{thm:main}}{1}}
To prove Theorem~\ref{thm:main} in the noninteger case, we shall
need the following approximation lemma. Write $\|y\|$ for the
distance from $y$ to the nearest integer.

\begin{lemma}\label{lem:net}
Fix an integer $q\ge1$, a real number $c$ and constants $0<u<v$
and $\lambda>0$. For every sufficiently large $X$, every interval
$I\subset [uX,vX]$ of length at least $\lambda\sqrt X$, every residue
$r$ modulo $q$ and every real $z$, there is an integer $a\in I$ with
$$
 a\equiv r\pmod q,\qquad
 \|\sqrt2\,a-c\log a-z\|\le C X^{-1/2}.
$$
The constant $C$ depends only on $q,c,u,v,\lambda$.
\end{lemma}

\begin{proof}
Set $\omega=q\sqrt2$ and fix an integer $L\ge2$. Partition $[0,1)$
into $L$ half-open intervals of length $1/L$. By the pigeonhole
principle, two of the $L+1$ fractional parts $\{j\omega\}$,
$0\le j\le L$, lie in the same interval. Let $i<j$ be their indices
and set $d_0=j-i$ and $h_0=\lfloor j\omega\rfloor-\lfloor i\omega\rfloor$.
Then $1\le d_0\le L$ and
$$
 |d_0\omega-h_0|=|\{j\omega\}-\{i\omega\}|<\frac1L.
$$
Let $g=\gcd(h_0,d_0)$. Dividing $h_0$ and $d_0$ by $g$ gives
coprime integers $h=h_0/g$ and $d=d_0/g$ with $1\le d\le L$ and
$$
 |d\omega-h|=\frac{|d_0\omega-h_0|}{g}<\frac{1}{gL}\le\frac1L.
$$
Since $|2q^2d^2-h^2|\ge1$,
$$
 1\le |d\omega-h|\,|d\omega+h|\le (2\omega+1)d/L.
$$
Thus $d\gg_q L$. The points $jh/d$ modulo one for $0\le j<d$
form the equally spaced grid of mesh $1/d$. Each $j\omega$ is
within $1/L$ of the corresponding grid point. Consequently every
translate of the first $L$ points of the rotation comes within
$O_q(1/L)$ of every point modulo one.

Take $L=\lfloor\lambda\sqrt X/(2q)\rfloor$ consecutive terms
$a_0+qj$ of the required progression in $I$. Replacing
$c\log(a_0+qj)$ by $c\log a_0$ costs at most
$|c|qL/(uX)=O(X^{-1/2})$. The rotation estimate proves the lemma.
\end{proof}

Now we are in a position to prove Theorem \ref*{thm:main}.

\begin{proof}[Proof of Theorem~\ref*{thm:main}]
If $\alpha=k$, the progression $s_n=kn+1$ has constant gap $k$
and density $1/k$. By Fuller and Nichols \cite[Theorem~8]{FN}
with $r=t=1$ and $s=k$, we have
$$
 \theta_S(n)=k s_n+k\binom{k}{2}-k+1=k s_n+O_k(1).
$$

Assume henceforth that $k<\alpha<k+1$. We have $H(k)=0$ and
\begin{equation}\label{eq:H}
 H'(v)=\frac{(k-1)(v-k)}{v(v-k+1)}>0\quad(v>k),\qquad
 bH(\alpha)+k\delta=1 .
\end{equation}
In particular, $b$ is well defined.

We first verify that the sequence $S$ defined by \eqref{eq:rule}
has bounded gaps and positive natural density.
Choose a fixed $L$ so large that the rotation error in the proof
of Lemma~\ref{lem:net} is less than $\delta/4$.
On $L$ consecutive multiples of $q$ starting sufficiently far out,
the variation of $b\log a$ is less than $\delta/4$. Targeting
$\delta/2$ gives a member of $S$ in every such block.
Hence $s_{n+1}-s_n\le qL$ for all sufficiently large $n$.

To establish the density, we prove the estimate
$$
 \#(S\cap[1,X])=\frac{X}{k(k+1)}+O_\alpha(\sqrt X).
$$
To see this, take $L=\lfloor\sqrt Y\rfloor$ and the corresponding $d$
from the proof of Lemma~\ref{lem:net}. In $[Y,2Y)$ split each of the
two progressions into blocks of $d$ terms. On a full block the
fractional parts in \eqref{eq:rule} differ modulo one from a translated
grid of mesh $1/d$ by $O_\alpha(1/d)$, since the logarithmic term
varies by $O_\alpha(d/Y)$. Only $O_\alpha(1)$ grid points can lie this
close to either endpoint of $(0,\delta)$. Each block therefore gives
$\delta d+O_\alpha(1)$ terms of $S$. Counting the $O_q(Y/d)$ blocks
and allowing $O(d)$ for the remainders gives
$2\delta Y/q+O_\alpha(\sqrt Y)$ terms in $[Y,2Y)$. Summing over
successive halvings proves the formula. Thus $S$ has natural
density $1/(k(k+1))$.

It remains to prove that
$$
 \theta_S(n)=\alpha s_n+O_\alpha(\sqrt{s_n}).
$$
Define
$$
 F(a)=\sqrt2\,a-b\log a,\qquad
 T(m)=\sqrt2\,m-bk\log m,\qquad B=-bk\log k.
$$
If $m=a_1+\cdots+a_k$ with $a_i>0$ and $t_i=a_i/m$, then
\begin{equation}\label{eq:identity}
 T(m)=\sum_{i=1}^k F(a_i)+b\sum_{i=1}^k\log t_i.
\end{equation}
The linear terms thus depend only on $m$. The logarithms measure
how far the summands are from being equal.

Fix $x=s_n$ and put $\beta=m/x$. When $\beta\ge k$ and the $a_i$
are at least $x$, we have $t_i\ge1/\beta$ and $\sum t_i=1$. Hence
\begin{equation}\label{eq:extremes}
 B-bH(\beta)\le b\sum_{i=1}^k\log t_i\le B .
\end{equation}
The upper bound follows from the arithmetic-geometric mean inequality.
For the lower bound, the concave sum of logarithms takes its minimum
at a vertex of this simplex. There $k-1$ coordinates equal $1/\beta$
and the last equals $(\beta-k+1)/\beta$. Thus a representation by
$k$ terms of the tail must satisfy the following condition by
\eqref{eq:rule} and \eqref{eq:identity}.
\begin{equation}\label{eq:arc}
 T(m)\in J(\beta)+\mathbb Z,\qquad
 J(\beta)=[B-bH(\beta),\,B+k\delta].
\end{equation}
The length $bH(\beta)+k\delta$ reaches one precisely at
$\beta=\alpha$. This explains the choice of $b$. Below the transition
we shall find a target in the uncovered arc. Above it we shall use the
extra length to round real summands to distinct members of $S$.

We first find an omitted integer. For a fixed $A>0$ consider
$$
 \alpha x-(A+1)\sqrt x\le m\le\alpha x-A\sqrt x,\qquad
 m\equiv k\pmod q.
$$
For large $x$ these integers lie between $kx$ and $(k+1)x$.
Fewer than $k$ terms, each congruent to $0$ or $1$ modulo $q$,
cannot sum to $k$ modulo $q$. More than $k$ terms would exceed $m$.
Thus every representation must have exactly $k$ terms.

All the intervals in \eqref{eq:arc} for this range are contained in
$J(\alpha-A/\sqrt x)$. By \eqref{eq:H} its image misses an arc of
length at least
$$
 b\bigl(H(\alpha)-H(\alpha-A/\sqrt x)\bigr)
 \ge \frac{bH'(\alpha)A}{2\sqrt x}
$$
for all sufficiently large $x$. Apply Lemma~\ref{lem:net} with
$X=x$, $c=bk$, $u=k$, $v=k+1$ and $\lambda=1$, targeting the midpoint
of this arc. Its constant is independent of $A$. Choose $A$ so large
that $bH'(\alpha)A/4$ exceeds that constant. We obtain an $m$ for
which \eqref{eq:arc} fails, and hence
\begin{equation}\label{eq:lower}
 \theta_S(n)\ge\alpha x-(A+1)\sqrt x
\end{equation}
whenever the threshold exists.

For the upper bound we use exactly $k$ terms for every target $m$.
Let $r\in\{0,\ldots,k\}$ be the residue of $m$ modulo $q$. Prescribe
$r$ of the residues $r_1,\ldots,r_k$ to be $1$ and the others to be $0$.
We will first choose $k-1$ terms close to the same real number $mt$.
Their sum determines the last term, whose residue is then automatic.
To control its fractional part we use \eqref{eq:identity} in reverse.

Put $\eta=m^{-1/2}$. For $0<t\le1/k$ set
$$
 G(t)=b\bigl((k-1)\log t+\log(1-(k-1)t)\bigr).
$$
We claim that there is a constant $L>0$, depending only on $\alpha$,
such that for large $m$ a representation exists whenever
\begin{equation}\label{eq:target}
 \begin{gathered}
 T(m)\equiv G(t)+kz\pmod1,\qquad L\eta\le z\le\delta-L\eta,\\
 \max\{x/m,1/(k+1)\}\le t\le 1/k-2\eta .
 \end{gathered}
\end{equation}

Indeed, divide $[mt,mt+\sqrt m)$ into $k-1$ disjoint intervals of
equal length. By Lemma~\ref{lem:net} with $X=m$ and $c=b$, choose
$a_i$ in the $i$th interval for $1\le i<k$ so that
$$
 a_i\equiv r_i\pmod q,\qquad \|F(a_i)-z\|\le C_1\eta .
$$
These intervals lie in $[m/(k+1),m]$. Set $a_k=m-\sum_{i<k}a_i$.
It has residue $r_k$ and satisfies
$$
 a_k\ge m(1-(k-1)t)-(k-1)\sqrt m\ge m/k+(k-1)\sqrt m .
$$
All other terms are less than $m/k-\sqrt m$, so the terms are
distinct and all are at least $x$. The ratios $a_i/m$ differ from
$t,\ldots,t,1-(k-1)t$ by at most $(k-1)\eta$. Since all ratios
are at least $1/(k+1)$, the mean value theorem gives
$$
 \left|b\sum_{i=1}^k\log(a_i/m)-G(t)\right|\le C_2\eta .
$$
By \eqref{eq:identity} and \eqref{eq:target},
$\|F(a_k)-z\|\le ((k-1)C_1+C_2)\eta$. Taking
$L>(k-1)C_1+C_2$ puts every fractional part in $(0,\delta)$,
proving the claim.

Finally choose $D>0$ with $bH'(\alpha)D>2kL$. Suppose that
$m\ge\alpha x+D\sqrt x$ and put $\gamma=\alpha+D\eta$.
Then $m\ge\gamma x$ since $x/\sqrt m\le\sqrt x$.
For large $m$ we have $\gamma<k+1$, so we may let $t$ range from
$1/\gamma$ to $1/k-2\eta$. On this interval $G$ is increasing, with
$G(1/\gamma)=B-bH(\gamma)$, $G(1/k)=B$ and $G'(1/k)=0$.
As $t$ and $z$ vary over the indicated intervals, $G(t)+kz$
fills an interval of length
$$
 bH(\gamma)+k\delta-2kL\eta+O_\alpha(\eta^2)
 =1+\bigl(bH'(\alpha)D-2kL\bigr)\eta+O_\alpha(\eta^2)>1 .
$$
This interval represents every class modulo one, so \eqref{eq:target}
holds. Thus $\theta_S(n)\le\lceil\alpha x+D\sqrt x\rceil$ for all
large $n$. Earlier tails contain every later tail and hence are also
complete. Combining this bound with \eqref{eq:lower} proves
Theorem~\ref{thm:main}.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies}
During the preparation of this manuscript, the authors used a large language model to assist with mathematical exploration, verification of arguments, organization, and language editing. The authors take responsibility for all mathematical statements, proofs, references, and the final text.

\bigskip
{\small
\noindent\begin{minipage}{\linewidth}
\textsc{Guoqing Wang}\par
School of Mathematical Sciences, Tiangong University, Tianjin 300387, P.R. China\par
\emph{E-mail address}: \href{mailto:gqwang1979@aliyun.com}{\texttt{gqwang1979@aliyun.com}}
\end{minipage}\par
\medskip
\noindent\begin{minipage}{\linewidth}
\textsc{Xiangneng Zeng}\par
Sino-French Institute of Nuclear Engineering and Technology,
Sun Yat-Sen University, Guangzhou 510275, P.R. China\par
\emph{E-mail address}: \href{mailto:zengxneng@mail.sysu.edu.cn}{\texttt{zengxneng@mail.sysu.edu.cn}}
\end{minipage}\par}
\end{document}